\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\El}{\operatorname{El}}
\newcommand{\colim}{\operatorname*{colim}}

\newcommand{\Mon}{\mathbf{Mon}}
\newcommand{\Sets}{\mathbf{Set}}
\newcommand{\Ab}{\mathbf{Ab}}
\title{Free-monoid comparison can fail under total asphericity and hold without filteredness}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\hypersetup{pdftitle={Free-monoid comparison can fail under total asphericity and hold without filteredness},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A totally aspherical category in Grothendieck's sense can
index free monoids with injective nonerasing substitutions
for which the classifying space of the Grothendieck construction
is a prescribed wedge of two-spheres and the classifying space
of the monoid colimit is contractible. A single sphere already
occurs with countably many objects, an initial object, finite
hom-sets, only monomorphisms and finite-rank stages. We use
Quillen's Theorem A and Thomason's comparison, then compute the
integral chains by cutting words at descents. Conversely, every
connected nonempty category with exact integral colimits passes
all free-monoid tests, even with erasures. Fiedorowicz's
augmentation-ideal argument gives the extension to flat ideals.
The nonfiltered example of Isbell and Mitchell thus passes every
test. For total categories bounded expansion suffices, and the
comparison for arbitrary monoids is always $2$-connected.
\end{abstract}

\section{Two negative answers}

Total asphericity is not enough for the comparison with a strict
colimit of free monoids. Conversely, passing all such comparisons
does not force the indexing category to be filtered. We give
a geometric obstruction in degree two, the first possible
degree, and an algebraic sufficient condition independent of
word length.

All categories are small. We write \(N\) for nerve and \(B\) for
its realization. A monoid is a category with one object. We use
the convention that \(xy\) traverses first \(x\), then \(y\).
The opposite convention reverses all nerve strings. For a diagram
\(F:A\to\Mon\) set \(M=\colim_A^{\Mon}F\) and consider
\[
 q:B\!\int_A F\longrightarrow BM.
\]
It forgets transport arrows and applies the monoid cocone.
Colimits throughout are taken among all monoids. The distinction from a
homotopy colimit \emph{in monoids} is essential. Panov, Ray
and Vogt \cite[Theorem~7.12 and Proposition~7.15, pp.~22--24]{PRV}
compare the based homotopy colimit of classifying spaces with
the classifying space of the monoid homotopy colimit. Their
comparison square does not assert an equivalence to the
classifying space of an unrestricted ordinary monoid colimit.
An indexing category is \emph{integrally exact} if
\(\colim_A:\Ab^A\to\Ab\) is exact. We use the action formulation
of \emph{totality}. The category must be nonempty and connected,
and every connected component of the category of elements of every
covariant set-valued functor must have weakly contractible nerve.
For a monoid \(T\) write \(I(T)=\ker(\Z[T]\to\Z)\) for its left
augmentation ideal.

Here totality means Grothendieck's change-of-base property for
weak homotopy equivalences \cite[XII, V.2.3, Definition~1, p.~63,
manuscript pp.~88--89]{Groth}, in its equivalent action formulation
\cite[Proposition~2.3, p.~4]{Total}. Our question is whether this
property suffices for $q$ to be a weak equivalence for every
diagram of free monoids, and whether passing all these tests
forces filteredness. Generators may map to arbitrary words,
including the empty one.
\begin{theorem}\label{thm:main}
For every cardinal $\kappa$ there is a total category $A$ with
initial object, finite hom-sets and only monomorphisms, and
a diagram of finite-rank free monoids with injective nonerasing
substitutions, such that
\[
 B\!\int_A F\simeq\bigvee_{\kappa} S^2,\qquad BM\simeq *.
\]
For countable $\kappa$ the category can be chosen countable.
Every nonempty connected integrally exact category passes
every free-monoid comparison, including the nonfiltered
category of nonempty finite linear orders and increasing injections.
\end{theorem}

The example keeps the two ends of a substituted word but forgets
its internal cuts. Each ordered pair of a right and a left endpoint
carries an independent colour. Multiplication loses the colour
at a cut; a nerve simplex can retain it. For a binary palette
this already detects one sphere. The issue is to keep the indexing
category total while allowing arbitrary colours. Isolated endpoints
supply the missing intersections of word supports; a functorial
subdivision gives the cosieves needed for Quillen's Theorem~A.

\paragraph{Methods and locations.}
Thomason's comparison identifies the source with a degreewise
colimit in the total case (p.~\pageref{lem:action}). Functorial
amalgamation (p.~\pageref{lem:amal}) and exact intersections
(p.~\pageref{lem:word-supports}) lead to the action calculation
(p.~\pageref{cor:word-total}). The integral chains admit two
contractions (p.~\pageref{thm:coloured-word-wedge}).
In the other direction Fiedorowicz's derivation and covering
arguments show how flatness at the stages descends under
exactness (p.~\pageref{thm:exact}). Isbell and Mitchell's
example then separates comparison from filteredness.
We also give the precise two-dimensional bound, a derived test
and a length condition under which no obstruction can occur.
The last is pointwise in each generator, after removing letters
that eventually disappear.

\section{What the comparison sees}

\begin{lemma}\label{lem:action}
For a total $A$, put $X=\colim_A NF$ in simplicial sets.
Up to natural weak equivalence, $q$ is the map $|X|\to BM$.
It induces the canonical isomorphism of fundamental groups
with the universal group $\Gamma=M^{\rm gp}$.
\end{lemma}
\begin{proof}
Use Thomason's theorem \cite[Theorem~1.2]{Thomason} in the
explicit formulation and proof of Cegarra
\cite[Theorem~1, pp.~1--2; \S3.1, (9), p.~7;
Theorem~3, pp.~13--14]{Cegarra}, reversing base and fibers for
the covariant convention. It compares the diagonal simplicial
replacement with the nerve of the Grothendieck construction.
The cocone sends transport arrows to identities, so the composite
is the usual projection followed by the stage maps to $NM$.
In each nerve degree the replacement is the nerve of the
category of elements of the stage sets. Its projection to the
set of components is a weak equivalence by totality; hence so
is the diagonal map to $X$ \cite[IV, Proposition~1.7 and
Example~1.8, p.~199]{GJ}. This last argument applies to any
simplicial-set diagram. The one vertex of $X$ gives an edge
presentation with exactly the stage multiplication relations
and the identifications along substitutions. It presents the
universal group of the monoid colimit, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:basis}
Passing every free-monoid comparison implies totality;
in fact totality is equivalent to passing the tests where every
map takes basis elements to basis elements.
\end{proposition}
The smaller test detects ordinary set actions by shifting their
homology up one degree. It cannot see colours at a cut.
\begin{proof}
For a set $S$, the one-vertex graph with a loop for each element
maps to the nerve of the free monoid by the generator edges.
This is a weak equivalence: both have the free group as
fundamental group, and the universal covers are acyclic. For the
graph this is the Cayley tree. For the nerve use the free
augmentation ideal and bar calculation on
p.~\pageref{thm:exact}, which only use the stage monoid.

These graph models are natural for maps of sets. For total
$A$ the degreewise colimit of the graphs for $S:A\to\Sets$
models their homotopy colimit by Lemma~\ref{lem:action}.
It is the graph on the set colimit, since the vertices are
identified. The free-monoid functor preserves colimits, so
the specified map is a weak equivalence.

Conversely the trivial free monoid forces $BA$ weakly
contractible. Use the graphs for any $S$. In the simplicial
replacement the constant vertex subdiagram has diagonal $NA$;
relative to it the normalized vertical chains are just
$\Z[S]$ in degree one. The diagonal chain comparison
\cite[Theorem~26.1, pp.~23--25]{Jardine} thus identifies the
source homology in degree $j+1$, for $j\ge1$, with
$H_j(B\El_A S;\Z)$: the horizontal chains are the ordinary
chains of that category of elements. The target is a graph
up to homotopy. Consequently every action component is acyclic,
which is the equivalent integral test
\cite[Lemma~2.2 and Proposition~2.3, p.~4]{Total}.
\end{proof}

\section{An indexing category built from words}\label{sec:word}

Fix a small set of colours $C$ with distinguished element $0$.
We allow the empty object. Endpoints form a finite linearly ordered
set, each of type \(L\) or \(R\); a token pairs two consecutive
endpoints, of types \(L,R\) in that order. Tokens are disjoint.
An endpoint in no token is a marker. Each pair consisting of one
endpoint of each type, in either relative order, has an arbitrary
colour in $C$. A map is a colour- and type-preserving increasing
injection of endpoints together with an image for each token:
a nonempty increasing word of target tokens, beginning at its
specified left endpoint and ending at its specified right endpoint.
It may skip tokens or markers in between. Consequently the words
for different tokens are disjoint and ordered. A marker can map to
any endpoint of the same type. Composition substitutes the words.
The colour is a property of the endpoints even if they belong to
the same token. This last convention is used throughout.

For a finite object \(D\), write \(E_D\) and \(T_D\) for its endpoint
and token sets. Use the following finite underlying set, with two
disjoint sorts:
\[
 |D|=E_D\ \sqcup\ \bigl(\mathcal P(T_D)\setminus\{\varnothing\}\bigr).
\]
A nonempty subset encodes its increasing word. A map acts on
endpoints by the prescribed injection, and on a word by the union
of the images of its constituent tokens. These maps of underlying
sets are injective, by disjointness of the nonempty token images.
They are functorial and faithful. A bijection induced by a map is
an isomorphism: endpoints are in bijection, and surjectivity on
words forces every single token to be the image of a single token.
Every finite object is rigid. In particular this is a concrete
category of embeddings, and not merely a system of formal
restrictions on endpoint functions.

Call this category $A=A(C)$, using a skeleton. Denote by
$c(R,L)$ the colour of a right and a left endpoint. Let $F$
be free on the tokens, acting on arrows by the specified
substitutions. The endpoint map alone would be inadequate:
a word can omit a middle token and have the same two outer
endpoints. The empty object is initial.

\begin{lemma}\label{lem:amal}
For any base $B$ and fixed arrow out of it, there is a functorial
amalgam with each varying arrow out of $B$. The two underlying
sets meet exactly in the image of $B$. Every nonempty full
cosieve in $B/A$ is contractible.
\end{lemma}
We first arrange one overlap between two subdivided lists.
The first selected token of the varying list and the last of the
fixed list share a token. Isolated endpoints complicate the
formula, so we attach a temporary token at each marked endpoint.
A residual token keeps the original incidence data recoverable.
\begin{proof}
\par\smallskip\noindent\emph{First step. A base made entirely of tokens.}

Assume first that \(B\) consists of tokens only. In \(B/A\), fix \(Y\) and allow \(T\) to vary. All list choices below refer to the given structure arrows. For a base token \(b\), write
\[
 (t_1,\ldots,t_m),\qquad(c_1,\ldots,c_n)
\]
for its selected tokens in \(T\) and \(Y\), respectively. Here \(m,n\ge1\), and the notation is local to \(b\). A span means the entire interval of items from the first selected token through the last, including every skipped item, whether an isolated marker or a token. Different base tokens have disjoint ordered spans.

Construct \(J_Y(T)\) in the following way.

\par In the ordered item list of \(T\), replace \(t_1\) for each base token by a copy of the whole corresponding span of \(Y\). Denote the copied selected tokens by \(h_1,\ldots,h_n\). We specify the two endpoint identifications below. In particular the right endpoint of \(h_n\) will represent that of \(t_1\), which may differ from the image of the right endpoint of \(c_n\).
\par The complementary gap of \(Y\) before a span is the interval following the preceding span and preceding this span. For the first span use the initial gap. Insert each such gap just before its copied span in the result of step 1. Insert the final gap of \(Y\) after all remaining \(T\)-items. If \(B\) is empty there is only this final gap, namely the whole of \(Y\). Thus \(J_Y(T)\) then consists of \(T\) followed by \(Y\).
\par Send the token \(t_1\) to the selected list \((h_1,\ldots,h_n)\). Every other token and every isolated endpoint of \(T\) maps to its retained item. From \(Y\) send each \(c_i\), \(i<n\), to \(h_i\), and send
\[
 c_n\ \longmapsto\ (h_n,t_2,\ldots,t_m).
\]
Send every skipped or complementary item of \(Y\) to its own copy. All token-endpoint images are forced by these lists.

The two maps on endpoints are strictly increasing. Indeed, the only enlarged images are the spans of \(t_1\) and \(c_n\), and every subsequent item of the same side lies after the entire corresponding image. The two composites out of \(B\) agree, with common selected list
\[
 (h_1,\ldots,h_n,t_2,\ldots,t_m).
\]
The endpoint images of the two sides intersect exactly in the endpoint image of \(B\). Within a base span the shared endpoints are the left endpoint of \(h_1\) and the right endpoint of \(t_m\) if \(m>1\), or of \(h_n\) if \(m=1\). In particular \(h_n\) can carry a left endpoint coming only from \(Y\) and a right endpoint coming only from \(T\). This is why no equality of old diagonal colours should be imposed on the two sides. Give each pair of endpoints inherited from a single side its prescribed colour. Where both rules apply they agree by the structure maps of \(B\). Give all remaining pairs colour zero. This defines the object and both arrows in \(A\).

We verify functoriality, including substitutions with gaps. Let \(k:T\to T'\) be over \(B\), use primes for the new selected lists, and retain \(Y\) fixed. Since composition is concatenation, each \(k(t_i)\) is the corresponding nonempty consecutive sublist of the \emph{selected list} of \(T'\), even though arbitrarily many other \(T'\)-items can intervene. Write \(k(t_1)=(t'_1,\ldots,t'_r)\). Define \(J_Y(k)\) as follows.
\par Each copied complementary gap item or skipped span item of \(Y\) maps to the same copy. Each \(h_i\) with \(i<n\) maps to \(h'_i\).
\par Send \(h_n\) to \((h'_n,t'_2,\ldots,t'_r)\). In the case \(r=1\) this is just \(h'_n\).
\par On all retained \(T\)-items use \(k\), read in the retained \(T'\)-items. A retained \(T\)-token cannot use \(t'_1\) of any base span because the corresponding \(t_1\) already uses it and source spans are disjoint. Nor can a retained isolated endpoint map to an endpoint of such a first token, by strict endpoint order relative to the span of \(t_1\). Thus the rule also applies when \(k\) sends an isolated endpoint to a token endpoint.

The order check at the inserted gaps is essential. All old \(T\)-items preceding a replaced \(t_1\) have images before \(t'_1\), hence also before the inserted complementary gap immediately preceding that copied span. All old \(T\)-items following \(t_1\) have images after the last token of \(k(t_1)\). The terminal gap remains terminal. Inside the copied span every item before \(h_n\) is unchanged, and the extension of \(h_n\) begins exactly at \(h'_n\). These statements cover all neighbouring item comparisons.

The induced endpoint maps restrict to \(k\) on the \(T\) side and to the identity on the \(Y\) side under the displayed embeddings. Nonbase endpoints of either side stay nonbase by injectivity over \(B\), so a cross pair assigned colour zero stays a cross pair. Consequently all colours are preserved. On token lists, composing out of \(T\) amounts to replacing \(t'_1\) in \(k(t_1)\) by \(h'_1,\ldots,h'_n\), which is exactly the other composite. Composing out of \(Y\) sends \(c_n\) to the list beginning with \(h'_n\) followed by the remaining selected tokens in \(T'\), since the \(k(t_i)\) partition that selected list. This proves naturality on both sides. Identities are respected. For two successive maps, the rule for \(h_n\) concatenates the second-stage images of all members of \(k(t_1)\), replacing the first member's first entry by the corresponding \(h''_n\). This is exactly the rule for the composite. All other items compose by their original rules.

We have obtained a functor \(J_Y:B/A\to B/A\) with natural arrows
\[
 \operatorname{id}\ \longrightarrow\ J_Y\ \longleftarrow\ \operatorname{const}_Y .
\]

\par\smallskip\noindent\emph{Second step. Isolated base endpoints.}

For general \(B\), replace every isolated base endpoint by a token, retaining the specified endpoint and adding its missing opposite endpoint. Denote the resulting pure-token object by \(B^+\) and the structure map by \(i:B\to B^+\). Keep original token lists singleton, inherit the old colours and put zero on every pair involving a new endpoint. Restriction gives \(U:B^+/A\to B/A\).

We construct \(R:B/A\to B^+/A\) and a natural arrow \(\operatorname{id}\to UR\). Call an endpoint of \(T\) marked when it is the image of an \emph{isolated} endpoint of \(B\). The only auxiliary tokens needed are one new token at each marked endpoint, called its stub for this construction.

\par Replace a marked isolated \(L\) in \(T\) by a token retaining that \(L\), with new \(R\). Replace a marked isolated \(R\) symmetrically. Leave unmarked isolated endpoints alone.
\par Each old token of \(T\) has a residual token. If its left endpoint is marked, put a stub before the residual, retaining the old \(L\) at the stub and giving the residual a new \(L\). If its right endpoint is marked, put a stub after the residual, retaining the old \(R\) at that stub and giving the residual a new \(R\). Apply both instructions when both endpoints are marked. Any unmarked endpoint remains on the residual token. The old token maps to the whole resulting list, of length one, two or three.
\par Preserve all colours on the retained old endpoints, and assign zero to all other pairs.

A token selected by a base token has no marked endpoint, because every isolated base endpoint is strictly outside the span of that base token. Hence the pure-token map \(B^+\to R(T)\) can use the unchanged selected token lists of the original base tokens and the respective single stubs of isolated base endpoints. It preserves colours by construction. Its composite with \(i\) agrees with the composite through \(T\).

For \(k:T\to T'\) over \(B\), send each stub to the identically indexed stub. Send the residual of an old token \(t\) to the ordered list of the residuals of the tokens selected by \(k(t)\). Send an unchanged isolated endpoint to its old \(k\)-image in \(R(T')\). The verification uses two facts. First, no marked endpoint can occur strictly within the span of \(k(t)\), since it comes from a marked endpoint of \(T\) and \(k\) is strictly increasing. At either end of that span a marked endpoint occurs exactly when the corresponding endpoint of \(t\) is marked. Thus any new residual endpoint maps to the corresponding new residual endpoint. Second, if a marked isolated endpoint in \(T\) is sent to a token endpoint in \(T'\), its stub still maps to the corresponding stub. No old residual token was present there to require an additional image. Conversely, an unmarked isolated endpoint stays unmarked, even when it becomes a token endpoint. These facts give strictly ordered endpoint and token images. They preserve old colours and send fresh endpoints to fresh endpoints, so also preserve colour zero on the new pairs.

The maps respect \(B^+\), since its stubs are fixed and the original base-token lists are carried by the initial concatenation rule. The composite on each old token of \(T\) is exactly its original \(k\)-list with any required outer stubs inserted. This proves naturality of \(T\to UR(T)\). Functoriality follows by concatenating lists of residuals and composing the marked and unmarked endpoint maps. This includes both the case of two marked endpoints on the same old token and the case of a single marked endpoint that becomes attached only at a later stage.

\par\smallskip\noindent\emph{Contraction inside an arbitrary full cosieve.}

Fix \(Y\) in the nonempty full cosieve \(\mathcal V\) of \(B/A\). Apply the pure-token construction over \(B^+\) with fixed side \(R(Y)\) and variable side \(R(T)\). The natural arrows give the zigzag
\[
 T\ \longrightarrow\ UR(T)\
 \longrightarrow\ UJ_{R(Y)}R(T)\
 \longleftarrow\ UR(Y)\
 \longleftarrow\ Y .
\]
Every displayed object lies in \(\mathcal V\) for \(T\in\mathcal V\), by the outgoing arrows from \(T\) and \(Y\). Fullness makes these arrows and functors internal to the cosieve. On nerves this is a homotopy from the identity to a constant map. No cofinal-subcategory replacement is needed.

\par\smallskip\noindent\emph{Intersection.}
In the pure-base construction the selected words on the two sides
overlap in a connected pattern: $t_1$ meets every fixed selected
word and $c_n$ every varying selected word. All unselected tokens
are private to their respective sides. A union common to the two
word sorts must therefore consist of entire base words. After
adding the temporary tokens, every old off-base token still
contains a private residual token. Indeed the only new selected
tokens of the enlarged base are stubs. A common word from the
original sides cannot use a stub alone, since every old token
using one also uses its residual. Thus the only common words
are still words of the original base. The extra shared endpoints
of the pure base are fresh; the old sides share just the old
base endpoints. This proves the assertion on both sorts.
\end{proof}
\begin{lemma}\label{lem:word-supports}
Finite subobjects in a common ambient object are ordered by inclusion
of their underlying sets. Their set-theoretic intersection is the
underlying set of a finite subobject.
\end{lemma}
\begin{proof}
Regard \(P\to D\) as the set of its endpoint images and a sequence
of blocks, the nonempty subwords of \(D\) representing its single
tokens. Blocks have disjoint ordered spans; no endpoint of \(P\)
is internal to such a span. Its word sort consists of all nonempty
unions of these blocks. If \(|P|\subseteq |Q|\), every block of
\(P\) is uniquely a union of blocks of \(Q\). Taking those words
and the given endpoint inclusion gives the factorization through
\(Q\): the extremal endpoints of each union are the required ones,
and all endpoint data are restrictions from \(D\). It is unique.

For the intersection take the common endpoints with their inherited
data. Include the empty union provisionally. The finite families
of unions of \(P\)-blocks and of \(Q\)-blocks are each closed under
union, intersection and relative difference. Their intersection
has the same properties, so each nonempty common union is a
disjoint union of the minimal nonempty common unions. Each such
minimum has both outer endpoints common. It has no interior
common endpoint: if there were one, its left part, cut immediately
before a left endpoint or after a right endpoint, would be a
nonempty proper union on both sides. The cut splits no block of
either presentation because a presenting endpoint cannot lie
strictly inside a block span. The two parts are nonempty because
the first and last ambient token each have consecutive endpoints.
Consequently the outer endpoints of each minimum are consecutive
in the common endpoint order. Two different minima cannot share
an extremal endpoint, since that would give them a common token.
Their spans are therefore disjoint and ordered. Pair precisely
these endpoints to form tokens, leaving all other common endpoints
as markers. The resulting object is the required intersection,
including when only markers or nothing remain.
\end{proof}

There are three elementary reductions of \(D\):
\begin{enumerate}
\item remove one marker;
\item replace one token by its two markers, retaining both endpoints;
\item merge two neighboring tokens \(x,y\) with no intervening marker
into the single word \(xy\), erasing the two inner endpoints.
\end{enumerate}
The words describe subobjects of \(D\), not quotient arrows out of
\(D\). Every subobject is obtained by these reductions: replace the
tokens not used by any desired block by marker pairs, delete all
markers not among the desired endpoints, and successively merge
the surviving tokens of each block. A desired marker can only
occur outside all the block interiors, so no such merge is blocked.
Every reduction strictly decreases \(|D|\) in cardinality, even the
second reduction, which keeps all endpoints.

\section{Why every action has contractible components}

In the finite-palette case the amalgams produce a countable
homogeneous system. The issue is whether every open subgroup
has a smallest support. We reduce generation over an
intersection to a finite list of overlaps of elementary changes.
There are countably many objects and maps on a skeleton. Use the
strong Fra\"iss\'e construction (compare Fra\"iss\'e
\cite[\S8, Theorem~VI, pp.~383--385]{Fraisse} and Evans,
Hubi\v{c}ka and Ne\v{s}et\v{r}il \cite[Theorem~2.6, p.~8]{EHN}). Here is a
direct form that only needs the concrete finite sets above.
Form a chain of finite objects, satisfying at a later stage every
request to embed a finite extension of any subobject of a stage
over that subobject. This is possible by amalgamation and a
countable enumeration with dovetailing. Let \(U\) be the direct
union of the underlying sets. A support is the actual underlying
set of any finite subobject of any stage, with its induced
presentation. Such presentations are independent of the stage up
to unique isomorphism by the inclusion property. The supports
are cofinal among the finite subsets of \(U\) and closed under
intersection: perform any finite comparison at a common stage.

Let \(G\) consist of the permutations of \(U\) carrying supports
to supports by isomorphisms, with the same requirement on their
inverses. Use pointwise convergence. An isomorphism of two supports
extends to an element of \(G\): extend it alternately in each
direction over supports containing the next point, using the
extension property. The union and its inverse respect every support
because every finite support is eventually included at a finite
stage of the back-and-forth. Thus the category of actual supports,
with maps given by restrictions of elements of \(G\) landing in
the target support, is equivalent to the original category. Write
\(G_P\) for the pointwise stabilizer of a support \(P\). One has
\[
 \operatorname{Fix}_U(G_P)=P.
\]
Indeed, for \(z\notin P\), take a finite support containing \(P,z\).
Amalgamate two copies over \(P\) with intersection precisely \(P\),
embed over the original support, and extend the isomorphism onto
the second copy by homogeneity. This moves \(z\) and fixes \(P\).

\begin{lemma}[Elementary pairs]\label{lem:word-elementary}
Let \(A,B\) be subobjects of a support \(D\) obtained by one
elementary reduction each. Set \(S=A\cap B\). Then
\[
 \langle G_A,G_B\rangle=G_S.
\]
\end{lemma}
The useful feature of elementary reductions is that a moving cut
has just two moving endpoints, one of each type. In particular two
choices of a cut cannot identify a left endpoint with a right
endpoint. We prove that any two embeddings \(d_0,d_1:D\to U\)
coinciding on \(S\) are linked by a finite sequence of such embeddings
in which each successive pair agrees on \(A\) or on \(B\).
\begin{proof}
Work first in a finite ambient support \(E\) containing their images.
All refinements made below may be embedded over \(E\) into \(U\)
by the extension property.

We use two elementary operations on \(E\). We can put a new
marker in any gap outside a token, also at either extreme. We
can split a token into two consecutive tokens, with new inner
endpoints of types \(R,L\), mapping the old token to their
concatenation. In each case the old endpoint colours are unchanged,
and every colour involving a new endpoint may be chosen freely.
In particular we can always split the last or first constituent
of a specified nonempty word.

If the reductions coincide there is nothing to prove. First
suppose that the two reductions concern disjoint parts of the
list of tokens and markers. Reducing both gives their intersection.
Indeed, on endpoints one removes exactly the endpoints removed
by either operation. On words, replacing a token by markers forbids
its use, while a merger requires taking its two tokens together or
taking neither. These tests on disjoint places are independent.

Write the two original embeddings as \((i_0,j_0),(i_1,j_1)\),
displaying the two choices beyond the common reduced data.
For removal of a marker the choice is its location; for replacement
of a token by markers it is the word with the fixed endpoints;
for a merger it is the cut dividing the fixed word into two
nonempty consecutive subwords. We claim that, after a possible
refinement of \(E\), one choice \(j_*\) can be used with both
\(i_0\) and \(i_1\).
\begin{itemize}
\item If the \(j\)-choice is the word with fixed endpoints, use
\(j_0\) itself. No endpoints change and that span is disjoint
from the other choice.
\item If it is a cut, split one constituent of the fixed word
and take this fresh cut. The span is fixed and disjoint from
the other variation.
\item If it is a marker, take a new marker in the required gap.
The only potential extra ordering requirement is a second
moving marker in the same gap; put the new one before both old
choices of that other marker, or after both, as required. To
see that such insertion is legal in \(E\), it is enough to use
the location of one old \(j\)-marker, taking the earlier one
if it must precede both \(i\)-markers, the later one if it must
follow both. If that old marker image is a left endpoint of an
ambient token insert just before it; for a right endpoint insert
just after it. There is then no intervening ambient endpoint,
and no ambient token is broken. If the image is itself an
ambient marker either adjacent gap works.
\end{itemize}
For either fresh choice prescribe its endpoint colours with all
the relevant old endpoints according to \(D\), and its internal
colour if it is a cut. This is consistent: the only old variation
has at most one moving endpoint of each type and its endpoints
are disjoint from the fixed context. Any old endpoint used in both
prescriptions consequently has the same role. All old colours in
each requested copy already agree. Every unused colour can be
chosen freely. Thus the path is
\[
 (i_0,j_0),\quad(i_0,j_*),\quad(i_1,j_*),\quad(i_1,j_1).
\]

There are only two kinds of overlap.
\begin{enumerate}
\item Merge \(x,y\) or merge \(y,z\), where the three tokens are
consecutive with no intervening markers. The meet keeps the word
\(xyz\) and its outer endpoints, with all unaffected context.
Indeed the common subwords must use all three or none. In the
ambient support, write \(W\) for that fixed word. A copy of \(D\)
has two cuts \(p<q\) in \(W\). There are two old choices
\((p_0,q_0),(p_1,q_1)\). Split the last constituent of \(W\) to
create a fresh \(q_*\) after both \(p_0,p_1\). Its two endpoint
colours against either first cut can be prescribed simultaneously:
the old first cuts have at most one endpoint of each type in
each copy, and any shared endpoints play the same role. All
colours against the fixed context and within the new cut are
prescribed just once. Thus
\[
 (p_0,q_0),\quad(p_0,q_*),\quad(p_1,q_*),\quad(p_1,q_1)
\]
is a path. Fixing the first cut retains the entire word \(yz\);
fixing the second retains \(xy\). This checks agreement on the
actual reduced words, not just on endpoints.

\item Merge \(x,y\), or replace \(x\) by its two markers. The
meet keeps only the outer endpoints of this pair and the unaffected
context: a common word cannot contain \(x\), hence cannot contain
\(y\) either. The two ambient words \(W_0,W_1\) representing
\(xy\) may differ, but they end in the same ambient token since
their final right endpoint is common. Split that token into
\(U'V'\) with fresh middle endpoints. For each \(W_i\), move
the cut to this fresh split, leaving the entire word unchanged.
The new \(y\)-word in both copies is \(V'\); the new \(x\)-word
is the corresponding prefix through \(U'\). The only new colours
concern the common context, the common outer endpoints and the
new endpoints, hence are consistent. Each old copy is adjacent
to its modified copy by the merger, and the two modified copies
agree after replacement of \(x\) by its markers. When it is
\(y\) that is discarded, split the common first token instead.
\end{enumerate}

Apply this path statement to the inclusion of \(D\) and the
restriction of any \(g\in G_S\). Extend the intermediate embeddings
to \(g_i\in G\) by homogeneity, choosing \(g_0=1\) and \(g_s=g\).
Then \(g_i^{-1}g_{i+1}\) belongs to \(G_A\) or \(G_B\).
Their product is \(g\), giving the nontrivial inclusion. The
reverse inclusion follows from \(S\subseteq A,B\).
\end{proof}

\begin{proposition}[All open subgroups]\label{prop:word-stabilizers}
For any two supports \(P,Q\), one has the equality of abstract groups
\[
 \langle G_P,G_Q\rangle=G_{P\cap Q}.
\]
Every open subgroup is the pointwise stabilizer of a finite support,
allowing the empty support.
\end{proposition}
\begin{proof}
Take an ambient finite support \(D\) containing both sets. Induct
on the cardinality of its underlying set, counting both sorts.
If either support is \(D\), the assertion is immediate. Otherwise
choose elementary reductions \(A,B\) of \(D\) containing \(P,Q\)
respectively, possible by the factorization into reductions.
Then \(H=\langle G_P,G_Q\rangle\) contains both \(G_A\) and \(G_B\)
and therefore \(G_{A\cap B}\) by Lemma~\ref{lem:word-elementary}.
Apply induction inside \(A\) to \(P,A\cap B\). It gives
\(G_{P\cap B}\subseteq H\). Apply induction inside \(B\) to
\(P\cap B,Q\) to obtain \(G_{P\cap Q}\subseteq H\). The opposite
inclusion is automatic. No closure of generated subgroups is used.

If \(V\) is open, it contains the pointwise stabilizer of a finite
subset and hence of some finite support by cofinality. Choose
\(P\) with least underlying cardinality among such supports.
For \(g\in V\), conjugation gives \(G_{gP}\subseteq V\), so the
identity just proved gives \(G_{P\cap gP}\subseteq V\). Minimality
forces \(P=gP\); rigidity gives \(g|_P=1\). Thus \(V=G_P\).
The induction and this minimum argument are finite even when
there are arbitrarily long subdivisions in the directed limit.
\end{proof}

\begin{corollary}\label{cor:word-total}
The category $A(C)$ is total for every small pointed palette.
\end{corollary}
\begin{proof}
First take a finite palette. Lemma~\ref{lem:amal} and
Proposition~\ref{prop:word-stabilizers} supply the hypotheses
for the saturation argument of \cite[Proposition~3.2, Steps~1--2,
pp.~7--8]{Total}. To specify the application, identify two labels
of a set action if they become equal after one arrow, then
pass to the fixed points under $G_B$ of the directed union
of the quotient labels. In both steps the comparison of
element categories uses Quillen's Theorem~A
\cite[\S1, pp.~93--96]{Quillen}. The first comparison uses the
nonempty cosieve of extensions making two representatives equal;
the second uses the cosieve of embeddings at which a fixed class
acquires a representative. The latter is nonempty by putting
two supports in one stage. The same argument works at the
empty support, since Lemma~\ref{lem:amal} includes it.

Finally each orbit of the directed union is \(G/G_P\) by the open subgroup
proposition. Its fixed points under \(G_B\) are precisely the cosets
\(gG_P\) with \(gP\subseteq B\), by the fixed-set identity.
Restriction identifies these with maps \(P\to B\). This includes
\(P=\varnothing\), since the empty object is in the indexing
category. The category of elements of each representable has an
initial object. This proves the action formulation of totality;
the category itself is nonempty and connected by its initial object.

The finite-palette proof of totality suffices for every small
pointed palette \(C\). Indeed, the category is the directed union
of its full subcategories with colours in finite subsets containing
\(0\). Any set action restricts to all these subcategories.
A sphere in the realization of the nerve of an action component
lies in a finite subcomplex \cite[Proposition~A.1, p.~520]{Hatcher}. Join its vertices to the chosen base vertex by finitely many edge paths. This uses only one
finite palette; the sphere lies in one restricted component and contracts there. The empty object supplies
connectedness of the indexing category.

\end{proof}

\section{The homotopy lost by multiplication}
\begin{theorem}\label{thm:coloured-word-wedge}
For the free-monoid diagram on the tokens,
\[
 B\!\int_A F\simeq \bigvee_{s\in C\setminus\{0\}} S^2,
 \qquad
 B\!\left(\operatorname{colim}_A^{\mathbf{Mon}} F\right)\simeq * .
\]
The maps in the diagram are injective nonerasing substitutions
between finite-rank free monoids. If \(C\) is countable, the
indexing category has a countable skeleton and finite hom-sets.
\end{theorem}

The key is that substitutions preserve descents between successive
letters. A first descent gives a place to insert a cut, contracting
all chains that contain descents modulo simpler ones. The remaining
chains are matrices of independent endpoint colours. In the right
integral basis, every pattern of nonzero markings with two or more
supporting vertices admits a second contraction, this time by
inserting an unmarked vertex.

\begin{proof}
Each substitution is injective because the nonempty replacement
words have disjoint, ordered alphabets. A first output token
identifies the first input letter, so decoding proceeds uniquely.
The size assertions follow from finiteness of the endpoint lists.

Put \(M=\operatorname{colim}_A^{\mathbf{Mon}} F\). By the singleton
embeddings a token represents a class \(g_d\) determined by its
diagonal colour \(d\). For \(x<y\) choose their two diagonal
colours \(d,e\) and the colour \(f=c(R_y,L_x)\) independently.
Substituting \(xy\) for a singleton gives \(g_dg_e=g_f\).
Thus all generators have one idempotent class \(z\), distinct
from the unit by the cocone detecting nonemptiness. This proves
\(M=\{1,z\}\), and its zero contracts \(BM\).

By Lemma~\ref{lem:action} the degreewise colimit
\[
 X=\operatorname{colim}_A^{\mathbf{sSet}}NF
\]
models the source. The same lemma identifies $\pi_1|X|$ with
the universal group of $M$, which is trivial.

\smallskip\noindent
\emph{Removing descents.}
In normalized integral chains the nondegenerate \(n\)-simplices
are represented by tuples \((w_1,\ldots,w_n)\) of nonempty words.
The positions of empty words are invariant under substitution,
so degeneracy is detected on any representative. A descent in
\(w_1\cdots w_n\) is a consecutive pair in which the first
token is greater than or equal to the second. Every replacement
word is increasing, and the old descent test is preserved at
each boundary between replacements, even for a repeated letter.
Thus the number of descents, their order and the information
which of them are word boundaries are invariant in the colimit.

Filter the chains by at most \(q\) descents. Interior faces erase
word boundaries and end faces discard words, so these are
subcomplexes. In the relative complex of level \(q>0\) modulo
level \(q-1\), set \(h=0\) if the first descent is already a
word boundary. Otherwise, if it occurs inside \(w_i\), split
that word at the first descent and multiply by \((-1)^i\),
numbering from one. The split commutes with substitutions.

When a cut is inserted, face \(i\) removes it with net coefficient
one. Deleting an earlier boundary lowers the insertion index by
one, and inserting the cut raises the index of each later face
by one. These signs cancel all other internal terms of
\(\partial h+h\partial\). The same cancellation applies to end
faces preserving the descent count. An end face losing a descent
vanishes in the relative complex. When the chosen boundary was
already present, only its deletion can contribute to
\(h\partial\), giving the original simplex. Thus
\(\partial h+h\partial=1\) on each positive relative level.
Every chain uses finitely many simplices. Consequently homology
is computed by the no-descent subcomplex.

\smallskip\noindent
\emph{Ascending tuples.}
In a globally increasing tuple let \(L_i\) be the first left
endpoint and \(R_i\) the last right endpoint of \(w_i\).
Such simplices are in bijection with the arbitrary matrices
\[
 \bigl(c(R_i,L_j)\bigr)_{1\le i,j\le n}.
\]
The entries are invariant, and the object of \(n\) tokens with
these colours maps its singleton tuple to the given tuple by
the specified increasing words. This proves completeness of the
invariant, including representatives with skipped items.

With vertices numbered \(0,\ldots,n\), the matrix slots are
\[
\begin{array}{ll}
 c(R_j,L_{i+1}) & 0\le i<j\le n,\\
 c(R_i,L_{i+1}) & 1\le i\le n-1,\\
 c(R_i,L_{j+1}) & 1\le i<j\le n-1.
\end{array}
\]
These correspond to all vertex pairs, interior vertices, and
interior vertex pairs, respectively. Each face restricts the slots
to surviving vertices, with interior labels retained only at
vertices that remain interior. Indeed \(d_i\) for \(0<i<n\)
removes \(R_i,L_{i+1}\), and either end face removes both
endpoints of the corresponding end word.

\smallskip\noindent
\emph{The integral splitting.}
Express the free abelian group on the matrices as the tensor
product of one copy of \(\mathbf Z[C]\) for each slot. In each
factor use the integral basis
\[
 [0],\qquad [s]-[0]\quad (s\ne0).
\]
Mark the slots of the second kind and record their nonzero
colours. Forgetting a slot applies the augmentation in that
factor, hence annihilates the tensor if the slot was marked.
Every nonzero face preserves all markings with their induced
vertex indices.

Call a vertex active if a marked slot involves it. Fix the ordered
list of active vertices and the marked slots on it, including
their kind and colour. Any vertex used by a marked interior slot
must stay interior. This data indexes direct summands of the
chain complex, since a nonzero face cannot delete an active
vertex or turn a required interior vertex into an end vertex.

For \(r\ge1\) active vertices let \(k_0,\ldots,k_r\) count the
inactive vertices in the gaps, including the two outer gaps.
An internal gap has lower bound zero. An outer gap has lower
bound one exactly when the adjacent active vertex is required to
stay interior, and zero otherwise. There are no other restrictions.
Each allowed tuple gives one basis element, in degree
\(r-1+\sum_i k_i\). The differential decreases \(k_i\) by one,
when allowed, with coefficient
\[
 (-1)^{i+\sum_{j<i}k_j}
 \sum_{s=0}^{k_i-1}(-1)^s .
\]
Indeed all deletions in the same gap have the same output.
An impermissible deletion loses a marked slot and gives zero.

For a gap \(i\) of lower bound zero, increase \(k_i\) by one
on even lengths with sign \((-1)^{i+\sum_{j<i}k_j}\), and give
zero on odd lengths. The alternating sum gives the identity
in the anticommutator for that gap. Earlier deletions change
the insertion sign, and the insertion changes the signs of
later deletions, so all other terms cancel. This contracts
every summand with at least two active vertices by using an
internal gap.

For one active vertex the only marking is at that interior
vertex, so both outer lengths are positive. In either gap the
same insertion on positive even lengths contracts the lengths
greater than one, leaving length one unchanged. In fact the
anticommutator is the identity minus projection onto length
one, since deletion at length one is now forbidden. Applying
these two retractions leaves the single generator with both
lengths one, in degree two. With no active vertices there is
one tensor in each degree and the positive-degree differential
is \(\sum_{i=0}^n(-1)^i\), leaving only \(H_0=\mathbf Z\).

\smallskip\noindent
\emph{The surviving spheres.}
Write \(V=\bigoplus_{s\in C\setminus\{0\}}\mathbf Z e_s\)
and \(e_0=0\). The normalized two-cochain
\[
 \omega(u,v)
   =e_{c(R_{\operatorname{last}(u)},L_{\operatorname{first}(v)})}
\]
on nonempty words is substitution invariant. It is a cocycle
because \(\omega(v,w)=\omega(uv,w)\) and
\(\omega(u,vw)=\omega(u,v)\) on positive triples. The surviving
tensor indexed by \(s\ne0\) is the difference of the two ascending
two-simplices with all slots zero except for \(c(R_1,L_2)\),
which is \(s\) and \(0\), respectively. All three faces of either
simplex are the zero-diagonal singleton class. The difference is
a cycle evaluating to \(e_s\).

We have proved \(\widetilde H_2(|X|;\mathbf Z)=V\), with all
other reduced integral homology zero. By degree-two Hurewicz
choose a sphere representing each displayed class. Their wedge
gives an integral homology equivalence between simply connected
CW complexes, hence a weak equivalence by the homological form
\cite[Theorem~4.32 and Corollary~4.33, pp.~366--368]{Hatcher}
of Whitehead's theorem.
\end{proof}

\section{Integral exactness suffices}\label{sec:flat}

One does not need a basis if the augmentation ideal is flat.
We can now allow substitutions with erasures.
\begin{theorem}\label{thm:exact}
Suppose \(A\) is nonempty, connected and integrally exact. If
\(I(F(a))\) is flat over \(\Z[F(a)]\) for each \(a\), then \(q\)
is a weak equivalence. Both spaces are Eilenberg--Mac Lane spaces
for the group completion \(M^{\rm gp}\) in degree one.
In particular this applies whenever the \(F(a)\) are free, with
no restriction on the transition homomorphisms.
\end{theorem}

The algebraic observation is that after extension to a common ring,
augmentation ideals commute with monoid colimits. Exactness then
passes flatness from the individual stages to the target. On the
source one uses the same flatness on the individual pullback covers.

\paragraph{Induced ideals.}\label{lem:ideal}
Put $R=\Z[M]$ and $E_a=R\otimes_{\Z[F(a)]}I(F(a))$.
By Fiedorowicz \cite[Lemma~5.1 and its proof, pp.~323--324]{Fied},
the natural map $\colim_A E_a\to I(M)$ is an isomorphism.
The stated lemma is about pushouts; the split-extension adjunction
in its proof treats arbitrary colimits. For our left-module
convention, a map from the ideal represents a derivation
$d(st)=d(s)+s d(t)$, or a lift to the semidirect product over
the original monoid. For a free monoid the values on the
generators are free choices, so the elements $x-1$ for generators
$x$ form a module basis.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
A nonempty connected integrally exact category is total
\cite[Proposition~2.5, pp.~4--5]{Total}. We use $X$ and $\Gamma$ of
Lemma~\ref{lem:action}.
Restriction of scalars preserves injections. Thus every \(E_a\)
is flat over \(R\). Given any injection of right \(R\)-modules,
tensor it with each \(E_a\) and take the exact integral colimit.
Tensor commutes with colimits. The induced-ideal isomorphism proves
\(I(M)\) flat. Consequently
\[
 0\longrightarrow I(M)\longrightarrow R\longrightarrow\Z
 \longrightarrow0
\]
is a flat resolution. The universal cover of \(BM\) has chain
complex the left bar resolution tensored with the right sheet
module \(\Z[\Gamma]\), as in
\cite[Proposition 4.4, pp.~319--320]{Fied}. Its homology in degrees
above one vanishes. It is simply connected and hence weakly
contractible.

Pull the cover back to each stage nerve. The sets in degree \(i\)
are \(\Gamma\times F(a)^i\), with the first face transporting
the sheet by the first entry. Their ordinary simplicial colimit
is the universal cover of \(X\). Integral chains commute with this
colimit, and its exactness commutes with homology. At a stage,
the same bar calculation with \(\Z[F(a)]\) and the restricted
sheet module kills all homology above degree one by the
hypothesis. This conclusion does not require the stage cover to
be connected. The resulting universal cover of \(X\) is simply
connected and acyclic, hence weakly contractible as well.
\end{proof}

\begin{corollary}\label{cor:nonfiltered}
Nonempty finite linear orders and increasing injections pass all
the tests in Theorem~\ref{thm:exact} but are not filtered.
\end{corollary}
\begin{proof}
This is the exact, nonfiltered example of Isbell and Mitchell
\cite{IM}, stated by Mitchell \cite[pp.~9--10]{MFO}; see also
\cite[A.3, Theorem~{[4]}(iii), pp.~369--370]{AKR}.
To see the application of the criterion, spans complete by
interleaving ordered complements in the gaps of the common
base. The finite Ramsey theorem \cite[Theorem~B, pp.~267--269]{Ramsey} and the integral equalizer
lemma \cite[Lemma~4.1, pp.~6--7]{Binary} supply simultaneous
finite affine equalization. The two singleton inclusions into
a two-point order cannot be equalized by any injection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take a palette with $\kappa$ colours other than zero. The
underlying injections prove monicity. Corollary~\ref{cor:word-total}
and Theorem~\ref{thm:coloured-word-wedge} give the required
example. Theorem~\ref{thm:exact} and Corollary~\ref{cor:nonfiltered}
give the second assertion.
\end{proof}

\section{The first possible obstruction}

For the rest of the paper assume $A$ is total. Then any two
objects have a common successor and every span has a commuting
square \cite[Lemma~2.6 and Proposition~2.7, p.~5]{Total}.
Thus a finite family of stage elements can be moved to a
common stage. Equality of representatives in a set colimit is
witnessed at some common stage: complete successive turns of an
identifying zigzag by squares.
\begin{proposition}\label{prop:two}
For any monoid diagram, \(q\) is \(2\)-connected.
\end{proposition}
A surjection on cover chains does not by itself lift cycles.
The point is that the relations killing first chains of the
kernel already make the stage-element set into the right monoid.
\begin{proof}
Use \(X\) and \(\Gamma\) as in Lemma~\ref{lem:action}. The edge presentation there identifies
fundamental groups without an exactness assumption.
Write \(S=X_1\), the colimit of the underlying sets. In each
degree the map of unnormalized chain complexes of universal covers
is
\[
 C_j=\Z[\Gamma]\big[\colim_A^{\Sets} F(a)^j\big]
 \longrightarrow D_j=\Z[\Gamma][M^j].
\]
This is surjective since any finite list of products of stage
elements can be realized at a common successor. Write \(J\) for
its kernel, with \(J_0=0\).

Define \(x\sim x'\) in \(S\) if their images in \(M\) agree and
\([x]-[x']\in\partial J_2\), using the identity sheet.
For \(x\sim x'\), \(y\sim y'\), realize the pairs at stages and
write \(z,z'\in S\) for their respective products there. The
difference of the two chosen pairs lies in \(J_2\). Its boundary
is
\[
 \gamma_x([y]-[y'])-([z]-[z'])+([x]-[x']),
\]
where \(\gamma_x\in\Gamma\) is the image of \(x\).
It follows that \(z\sim z'\). This includes different choices of
representatives for the same pair. Thus \(S/{\sim}\) is a monoid,
using a common successor for triples to verify associativity.
Its stage maps are compatible monoid maps. They induce an inverse
to \(S/{\sim}\to M\), as checked on stage elements. Every
difference of generators in a fiber over \(M\) therefore belongs
to \(\partial J_2\). Their translates generate \(J_1\).
The long exact sequence of the covers gives a surjection on
second homology, hence on second homotopy groups.
\end{proof}

\begin{proposition}\label{prop:derived}
For free monoid values an exact obstruction is given by the
following complex in the derived category of left \(R\)-modules,
with \(R,E_a\) as in the induced-ideal calculation in Section~\ref{sec:flat},
\[
 T=\operatorname{Cone}\big(C^{\rm bar}_\bullet(A;E)
                  \longrightarrow I(M)[0]\big).
\]
Here the source is the ordinary bar complex of the indexing
category. The comparison is a weak equivalence if and only if
\(\Z[\Gamma]\otimes_R^{\mathbf L}T\) is acyclic. In particular,
the vanishing of \(L_j\colim_A E_a\) for just this diagram and
all \(j>0\) suffices.
\end{proposition}
To compare universal covers it suffices to remove one copy
of the sheet module on both sides. The bars above degree zero
then resolve the induced ideals. The stage resolutions split
before extension of scalars.
\begin{proof}
Let \(P_\bullet(U)\) be the free left bar resolution of
\(\Z\) for a monoid \(U\). Its vertical degree zero term is
\(\Z[U]\). Quotienting by that term and shifting the remaining
terms down one yields \(P^+_\bullet(U)\), a free resolution of
\(I(U)\). For the free stage monoids this last resolution
splits over the augmentation ideal, by the induced-ideal calculation in Section~\ref{sec:flat}.
Extension of scalars to \(R\) therefore still resolves \(E_a\).
Only the augmentation is used as a natural map.

The total complex
\[
 L=\operatorname{Tot}C_\bullet^{\rm bar}
   (A;\,R\otimes_{\Z[F(-)]}P^+_\bullet(F(-)))
\]
maps by a quasi-isomorphism to \(C_\bullet^{\rm bar}(A;E)\).
The cocone gives a map \(L\to P^+_\bullet(M)\) by the indexing
augmentation and maps on stage bars. Its cone is a bounded-below
complex of free \(R\)-modules computing \(T\).
Tensor it with the right sheet module \(\Z[\Gamma]\).

Before quotienting out vertical degree zero, the tensor comparison
is the simplicial-replacement comparison of the pulled-back covers
with the universal cover of \(BM\). In each stage its degree
\(i\) basis consists of a sheet and an \(i\)-tuple of stage
elements. By Lemma~\ref{lem:action}, the source computes
the homology of the universal cover of \(X\). The vertical
degree-zero subcomplexes map by the constant sheet augmentation
over \(A\), a quasi-isomorphism since \(BA\) contracts weakly.
Quotienting by these subcomplexes and shifting proves that the
tensor cone detects exactly whether the universal cover map is
an integral homology equivalence. The fundamental groups already
agree. This proves the criterion. The sufficient condition follows
from the induced-ideal calculation in Section~\ref{sec:flat}.
\end{proof}

\section{Pruning empty substitutions and bounding lengths}

Fix a basis at each stage. A generator is called erasable here
if some outgoing arrow sends it to the empty word. Commuting
squares imply that its image under any arrow consists of erasable
letters. Conversely, if an image consists entirely of such letters,
a single further arrow kills all of them, by finitely many squares.
Deleting all erasable letters therefore defines a quotient diagram
\(F'\) of free monoids with nonempty generator images along
every transition.

For each degree the map of colimits of nerves induced by
\(F\to F'\) is a bijection. Indeed any tuple at a stage and
the tuple obtained by erasing these letters have equal images
at one common later stage. This gives the inverse map on
colimits, represented by the unerased subwords. The monoid
colimit is unchanged since every erased letter already maps to
the identity in it. Totality consequently makes the comparison
for \(F\) equivalent to the comparison for \(F'\).
In what follows we may thus assume no generator is erased.
Then \(M\setminus\{1\}\) is a two-sided ideal. In fact
sending every nonempty word to the absorbing element in
\(\{1,0\}\) defines a cocone, and every element of \(M\)
is represented at a stage.

\begin{proposition}\label{prop:bounded}
Suppose that after the deletion just described the lengths of all
images of each fixed generator are bounded, with the bound permitted
to depend on the generator and its stage. Then \(q\) is a weak
equivalence.
\end{proposition}
\begin{proof}
Call a generator stable if all its images are single letters.
The stable letters form a set functor and their free monoids a
subdiagram. Choose an arrow maximizing the length of the image
of a fixed generator. Every letter in that image is stable,
since any further length increase would contradict maximality
and no other letter can disappear. By commuting squares, any
finite tuple of words enters the stable subdiagram along one
outgoing arrow. Consequently the inclusion induces a bijection
on the colimits in every nerve degree. For injectivity, equality
in a set colimit is witnessed by maps to a common stage with
equal images, by composing the zigzag using commuting squares.
Once stable, the representatives stay in the subdiagram.

For clarity the monoid colimit is also unchanged. A compatible
cocone on the stable monoids evaluates a word by choosing any
arrow carrying it into the stable subdiagram. Any two such
arrows have a commuting square, so the value is independent of
the choice. Common choices for pairs show multiplicativity.
Thus the comparison reduces to basis maps, and
Proposition~\ref{prop:basis} applies.
\end{proof}

This restriction cannot be dropped. In the binary example no
letter is erasable, but the image of a singleton can have any
positive length: prescribe the colour of the outer pair and
leave all remaining incidences free.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote this paper. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}